\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}
\renewcommand{\themaintheorem}{\Alph{maintheorem}}
\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\piece}[3]{%
  \par\Needspace{14\baselineskip}
  \setcounter{section}{0}\setcounter{subsection}{0}\setcounter{maintheorem}{0}%
  \setcounter{figure}{0}\setcounter{table}{0}%
  \renewcommand{\thesection}{#1.\arabic{section}}%
  \renewcommand{\theHsection}{#1.\arabic{section}}%
  \renewcommand{\theHequation}{\theHsection.\arabic{equation}}%
  \renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}%
  \renewcommand{\themaintheorem}{#1.\Alph{maintheorem}}%
  \renewcommand{\theHmaintheorem}{#1.\arabic{maintheorem}}%
  \renewcommand{\thefigure}{#1.\arabic{figure}}%
  \renewcommand{\theHfigure}{#1.\arabic{figure}}%
  \renewcommand{\thetable}{#1.\arabic{table}}%
  \renewcommand{\theHtable}{#1.\arabic{table}}%
  \phantomsection\label{part:#3}\pdfbookmark[0]{#1. #2}{unit#3}%
  \begin{center}\large\bfseries #1. #2\end{center}\par\nobreak}
\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Recovering Brown measure by low-rank rotations and optimal additive perturbations}}
\title[Brown measure by low-rank rotations]{Recovering Brown measure by low-rank rotations and optimal additive perturbations}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
Every uniformly bounded sequence of matrices converging in $*$-moments admits a perturbation recovering Brown measure and preserving every singular value. It suffices to rotate one Haar subspace of dimension $o(n)$ through an angle tending to zero. For contractions the same rotation succeeds almost surely whenever an additive perturbation within the prescribed vanishing rank fraction and norm budgets can succeed.

We determine the cost of choosing one perturbation for all spectral parameters. For weighted shifts we describe the attainable laws at exponential scales. For arbitrary matrices an additive perturbation on two independent Haar frames realizes the optimal limiting logarithmic potential under the singular-value criterion.
\end{abstract}
\maketitle
A rotation preserves the singular values of $A$ but changes those of $A-zI$. The distinction is visible already for a Jordan block. The first part constructs rotations and determines their cost. The second part compares all additive corrections with the same budgets.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part:unitI]{Rotations and the limiting laws of weighted shifts} & \pageref{part:unitI}\\
II. & \hyperref[part:unitII]{The additive optimum for arbitrary rank and norm budgets} & \pageref{part:unitII}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\begingroup
\piece{I}{Rotations and the limiting laws of weighted shifts}{unitI}
\newcommand{\papercontents}{\par\medskip\pdfbookmark[1]{Contents}{front-contents}\begingroup\small\tableofcontents\endgroup}

\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[I:proof:#1]{\ref*{I:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{I:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\newcommand{\Pot}{\mathcal U}
\newcommand{\Opt}{\mathcal M}
\newcommand{\DD}{\mathbb D}
\newcommand{\sn}{\mathfrak s}
\newcommand{\discav}{\int_{\DD}}
\newcommand{\diamE}{\mathcal E}

\section{Keeping the entire singular spectrum}
Closing a nilpotent shift into a cycle moves all its eigenvalues to the unit circle. It also repairs a missing singular value. Is that repair necessary? A rotation through a small angle in the plane of the first and last output vectors closes a cycle of length $n-1$ while leaving a zero eigenvalue. The other eigenvalues have modulus $|\sin\theta|^{1/(n-1)}$. The example suggests asking how much spectral regularization is possible when the positive factor in the polar decomposition is fixed.

Take complex contractions $A_n$ of size $n$ converging in normalized $*$-moments to $a$ in a finite von Neumann algebra with faithful normal tracial state $\tau$. Write $\mu_B$ for the empirical eigenvalue measure with algebraic multiplicities, and $\mu_a$ for Brown measure \cite{brown}. Its logarithmic potential is $u(z)=\tau\log|a-z|$. For each $n$ let $0\le k_n=o(n)$ be an integer and $0<t_n\le1$. Let $P_n$ project onto a Haar distributed $k_n$-plane. With $|\omega_n|=1$ and $|\omega_n-1|=t_n$, put
\[
                W_n=I+(\omega_n-1)P_n.
\]
Then $W_n$ is unitary, $(W_nA_n)^*W_nA_n=A_n^*A_n$, and $W_nA_n-A_n$ has norm at most $t_n$ and rank at most $k_n$.

\begin{maintheorem}\label{I:law}
The following statements are equivalent. The sequences of budgets are deterministic.
\begin{enumerate}
\item Some matrices $E_n$ of rank at most $k_n$ and norm at most $t_n$ satisfy $\mu_{A_n+E_n}\Rightarrow\mu_a$.
\item Almost surely $\mu_{W_n A_n}\Rightarrow\mu_a$.
\item Almost surely $\mu_{A_n+t_nP_n}\Rightarrow\mu_a$.
\end{enumerate}
The equivalence holds for either choice of angle and every coupling across sizes. For a suitable common choice of $k_n=o(n)$ and $t_n\to0$, both random conclusions hold simultaneously for any given countable family of such sequences.
\end{maintheorem}

The choice of subspace also determines which other laws occur. For a single Jordan block the uniform circle is only one among all possible limits. Even a nonradial law with a prescribed interior atom can occur under a rank-one rotation. For a prescribed norm bound $t_n=e^{-cn+o(n)}$ with $c>0$ the answer changes. Let $K$ be the support of a proposed limit with its holes filled. Theorem~\ref{I:condenser} gives a test using only $K$, the measure and $c$. Solve the Dirichlet problem with value zero on $K$ and one at the unit circle. The limiting law must contain $c$ times the inner boundary charge, normalized by $2\pi$. Together with the moment and domain conditions this suffices. For a disk of radius $R$ centred at zero the charge is uniform with total mass $1/\log(1/R)$. For a shifted disk even the directional distribution matters.

\begin{table}[H]\centering\small
\caption{Results. The last column leads to the proofs.}
\pdfbookmark[1]{Table of results}{front-resultsI}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}p{.25\linewidth}>{\raggedright\arraybackslash}Xr@{}}
\toprule
\textbf{Problem}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
All angular laws & The boundary charge criterion at every positive exponential rate, with an equivalent power sum problem. &\pfat{condenser}, \pfat{powersums}\\
Prescribed budgets & One rotation, a positive perturbation and unrestricted existence give the same criterion. &\pfat{law}\\
Weighted shifts & One rotation attains the best integrated radial counts at all radii. &\pfat{paths}\\
Prescribed laws & Sharp circle mass, positive additions, real reflections, direct sums and polynomial images. &\pfat{alllaws}, \pfat{jordan}, \pfat{univalent}\\
Stationary weights & Full limit set at subexponential rates. Rigidity and sharp outer circle mass at exponential rates. &\pfat{ergodic}, \pfat{radial}\\
Prescribed spectrum & One extra dimension retains every perturbed eigenvalue at rank one. Replacing a vanishing fraction meets the full bound. &\pfat{keep}, \pfat{slack}\\
One random subspace & Exponential tail bound for the integrated deficit, uniformly over the input matrix. &\pfat{projection}\\
Many matrices & Simultaneous approximation up to the pointwise optimum for subexponential families. &\pfat{families}\\
Adversarial input & The sharp leading minimax constant is one for both constructions. &\pfat{sharp}\\
Compression & A negative moment bound for a Haar compression of an arbitrary complex matrix. &\pfat{compression}\\
\bottomrule
\end{tabularx}
\end{table}

\'Sniady \cite[Theorems 6 and 7]{sniady} obtained regularization by small Gaussian noise and existence of deterministic perturbations of vanishing norm. Guionnet, Wood and Zeitouni \cite{gwz} give conditions under which polynomially small Gaussian perturbations suffice. Here the entire singular spectrum can be prescribed by the input, even at a rank and norm budget selected in advance for which success is just possible. Rescaling treats uniformly bounded sequences, with the norm budget measured in units of the common bound.

\subsection{The determinant comparison}
Write $d\nu=d^2z/\pi$ on $\DD=\{|z|<1\}$. Use the increasing singular values $s_j$ of $B=A-zI$ and the natural logarithm. Define
\begin{equation}\label{I:opt}
 \Pot_X(z)=n^{-1}\log|\det(X-zI)|,\qquad
 \Opt_A(z)=\Pot_A(z)+\frac1n\sum_{j=1}^k\log(1+t/s_j).
\end{equation}
Off the spectrum, $\Opt_A$ is the largest potential obtainable at that point with rank at most $k$ and norm at most $t$. Indeed $|\det(I+B^{-1}E)|\le\prod_j(1+\sigma_j(B^{-1}E))$, by expanding in traces of exterior powers, where $\sigma_j$ denotes decreasing singular values. These are at most $t/s_j$ and vanish after $k$. Adding $t$ along the first $k$ singular pairs gives equality. Write
\begin{equation}\label{I:loss}
 \diamE(A,X)=\int_\DD(\Opt_A-\Pot_X)\,d\nu
\end{equation}
for any admissible output. One matrix $X$ must serve the entire disk.

\begin{maintheorem}\label{I:projection}
Let $\|A\|\le1$, $1\le k\le n/2$, $0<t\le1$, $|\omega|=1$, $|\omega-1|=t$, and $P$ be a Haar rank-$k$ projection. For either $X=(I+(\omega-1)P)A$ or $X=A+tP$, absolute constants $C,c>0$ give
\[
 \Pr\{n\diamE(A,X)>k\log(n/k)+Ck+x\}\le e^{-cx}
 \qquad (x\ge0).
\]
The same estimate holds on each fixed larger disk with normalized area and constants depending on its radius.
\end{maintheorem}

\section{A random compression uses both sides of a matrix}
Write $P=QQ^*$ with $Q$ an $n$ by $k$ Haar frame. A rotation moves the spectral parameter from $z$ to $w=\bar\omega z$ on one subspace, and a positive addition moves it to $w=z-t$. In both cases
\begin{equation}\label{I:pencil}
 \frac{|\det(X-zI)|}{|\det(A-zI)|}
   =|\det Q^*C_z Q|,\qquad
 C_z=(A-wI)(A-zI)^{-1}=I+(z-w)B^{-1}.
\end{equation}
For the rotation multiply $X-zI$ on the left by $I+(\bar\omega-1)P$. Then apply $\det(I+UV)=\det(I+VU)$. The two compressing frames in \eqref{I:pencil} are identical. To separate them we use the phases in a Gaussian representation.

\begin{figure}[!htb]\centering
\begin{tikzpicture}[x=.96cm,y=.93cm,>=Latex]
\begin{scope}[shift={(0,0)}]
\draw[->,gray] (-.2,0)--(4.2,0);
\draw[->,gray] (0,-.2)--(0,3.35);
\draw[navy,domain=0:78,samples=41,dashed] plot ({3*cos(\x)},{3*sin(\x)});
\draw[->,ultra thick,navy] (0,0)--(1.50,2.598) node[above]{$z$};
\draw[->,ultra thick,sea] (0,0)--(2.8191,1.026) node[right]{$w$};
\draw[->,thick,rust] (2.8191,1.026)--node[above right]{$z-w$}(1.50,2.598);
\draw[->,navy] (60:1) arc[start angle=60,end angle=20,radius=1];
\node[navy] at (1.35,.96){$\bar\omega$};
\node[anchor=west] at (.05,-.57){$|z-w|=t|z|$};
\end{scope}
\draw[gray!50] (4.8,-.65)--(4.8,3.48);
\begin{scope}[shift={(5.6,0)}]
\node at (3.6,3.05){$2^k\det(G^* C G)$};
\node at (1.4,1.8){\color{sea}$H^*+D^*J^*$};
\node at (3.58,1.8){$C$};
\node at (5.8,1.8){\color{navy}$H+J D$};
\draw[->,thick,sea] (1.4,1.43)--(1.4,.54);
\draw[->,thick,navy] (5.8,1.43)--(5.8,.54);
\node[sea] at (1.4,.15){$H^*$};
\node[navy] at (5.8,.15){$J D$};
\draw[->,gray,thick] (3.58,2.68)--(3.58,2.19);
\node at (3.6,-.52){$[d_1\cdots d_k]\;2^k\det(G^*CG)=\det(H^*CJ)$};
\end{scope}
\end{tikzpicture}
\caption{Left, rotating the output changes the pencil only along the chosen subspace. Right, a positive power of every phase forces every column on the right to use $J$ and every row on the left to use $H^*$. The coefficient therefore sees independent Gaussian matrices even when the two frames of the original compression coincide.}\label{I:fig:phase}
\end{figure}

\begin{lemma}\label{I:compression}
For each complex $n$ by $n$ matrix $C$ of rank at least $k$ and $0<\alpha<1/2$,
\[
 \E\left(\frac{\prod_{j=1}^k\sigma_j(C)}{|\det Q^* C Q|}\right)^\alpha
       \le (C_\alpha n/k)^{\alpha k}.
\]
\end{lemma}
\begin{proof}\proofmark{compression}
Let $G$ have independent standard complex Gaussian entries, of second moment one. In the polar decomposition $G=Q(G^*G)^{1/2}$ the frame is Haar independent of $G^*G$ by unitary invariance. The determinant of $G^*CG$ is $\det(G^*G)\det(Q^*CQ)$. Jensen's inequality and the Gram determinant bound give $\E\det(G^*G)^{-\alpha}\ge n^{-k\alpha}$.

Take independent copies $H,J$ of $G$, and independent uniform phases $d_i$ forming the diagonal of $D$. The matrix $(H+JD)/\sqrt2$ has the law of $G$. In each phase the determinant of $G^*CG$ has powers $-1,0,1$. The coefficient of the product of all phases is $2^{-k}\det H^*CJ$, as in Figure~\ref{I:fig:phase}. If $f(d)=a d+b+c/d$, then
\[
 \int_{|\zeta|=1}|f(\zeta)|^{-\alpha}\,\frac{|d\zeta|}{2\pi}
 \le L_\alpha |a|^{-\alpha}.
\]
Indeed factor $df(d)$, apply Cauchy--Schwarz and use
$\sup_{v\in\C}\int_0^{2\pi}|e^{is}-v|^{-2\alpha}\,ds<\infty$.
For $1/2\le |v|\le2$ this follows by comparison with circular distance to $\arg v$, and outside this annulus the distance is bounded below. Iterate by Tonelli to extract the chosen coefficient at cost $L_\alpha^k$.

Conditionally on $J$, $|\det H^* C J|$ has the law of $|\det Z|\det(J^*C^*CJ)^{1/2}$ for a standard complex Gaussian $k$ by $k$ matrix $Z$ independent of $J$. By Cauchy--Binet in a right singular basis the second factor is at least $\prod_{j\le k}\sigma_j(C)$ times the modulus of a second standard Gaussian determinant of order $k$. Orthogonalizing the columns gives
\[
 \E|\det Z|^{-\alpha}
 =\prod_{j=1}^k\frac{\Gamma(j-\alpha/2)}{\Gamma(j)}
 \le \frac{C_\alpha^k}{(k!)^{\alpha/2}},
\]
since the squared distances are gamma variables of shapes $k,k-1,\ldots,1$. The bound follows directly from the gamma recurrence and $1-x\le e^{-x}$. Combining the estimates and $k!\ge(k/e)^k$ proves the lemma.
\end{proof}

\section{One projection at all spectral parameters}
\begin{proof}[Proof of Theorem~\ref{I:projection}]\proofmark{projection}
We work on the disk $D$ of radius $R\ge1$ with normalized area $\nu_R$. Put $b=R+2$ and $d=|z-w|$. Omit the null set of points where either pencil is singular or $d=0$. For $m=\#\{j\le k:s_j\le d/2\}$ the singular value perturbation bound gives
\[
 \sigma_j(C_z)\ge d/s_j-1\ge d/(2s_j)\qquad(j\le m).
\]
If $s'_i$ are the increasing singular values of $A-wI$, then
$\sigma_k(C_z)\ge s'_{n-k+1}/b$ by $C_zB=A-wI$.
Thus with $T_z=\prod_{j\le k}\sigma_j(C_z)$,
\begin{align}
 \log\frac{\prod_{j\le k}(1+t/s_j)}{T_z}
 &\le k\log(2+2t/d)+k\log(b/s'_{n-k+1})\notag\\
 &\le k\log(2+2t/d)+\frac{k}{n-k+1}
              \log\frac{b^n}{|\det(A-wI)|}. \label{I:twoparts}
\end{align}
Indeed the first $m$ ratios are at most $2+2t/d$. Each remaining numerator is at most $1+2t/d$. For the last inequality, at least $n-k+1$ nonnegative terms $\log(b/s'_j)$ dominate $\log(b/s'_{n-k+1})$.

The first term integrates to $O_R(k)$ since $t/d$ equals one or $1/|z|$. The map $z\mapsto w$ preserves area. Each eigenvalue $\lambda$ contributes at most $\log b+1/(2R^2)$ to the integrated logarithm in the second term, by integrating $\log^+(1/|w-\lambda|)$ on the unit disk about $\lambda$. The second term therefore also costs $O_R(k)$. This step permits a single fixed rotation even at pencils where its unrotated complement is almost singular.

Put $Y_z=\log(T_z/|\det Q^*C_zQ|)\ge0$ by the norm of the $k$th exterior power. Lemma~\ref{I:compression}, Jensen's inequality and Tonelli give
\[
 \E\exp\left(\alpha\int_D Y_z\,d\nu_R\right)
 \le\int_D\E e^{\alpha Y_z}\,d\nu_R
 \le (C_\alpha n/k)^{\alpha k}.
\]
Equations \eqref{I:pencil} and \eqref{I:twoparts} bound $n\diamE$ on this disk by $\int_DY_z\,d\nu_R+O_R(k)$. Take $\alpha=1/4$ and use Markov's inequality.
\end{proof}

\begin{corollary}\label{I:families}
For each $n$ fix a nonempty family of $\exp(o(n))$ contractions. Each may have its own $t$ and choice of angle. With $k=o(n)$, the maximum of $\|\Opt_A-\Pot_X\|_{L^1(D)}$ over this family, for both constructions using the same projection, tends to zero almost surely on every bounded disk. The same assertion holds for all $k\le K_n=o(n)$ at once using a single Haar flag, with the stated family size at each rank.
\end{corollary}
\begin{proof}\proofmark{families}
For each fixed positive rational $\eta$ use $x=n\eta$ and sum the probabilities over all tests and ranks. The series in $n$ converges. Apply Borel--Cantelli on disks of integer radius and use $(K_n/n)\log(en/K_n)\to0$. Rank zero gives equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:law}]\proofmark{law}
On measures supported in a fixed disk, weak convergence is equivalent to local $L^1$ convergence of their logarithmic potentials to the given potential. Truncate the kernel below at $\log\epsilon$. The truncated potentials converge locally by bounded convergence, and the missing integral against area on any disk is at most $\pi\epsilon^2/2$ by translation. Conversely take the distributional Laplacian and use compact support.

For fixed $\epsilon>0$,
\[
 V_{n,\epsilon}(z)=n^{-1}\sum_j\log\max(s_j(z),\epsilon)
     \longrightarrow u_\epsilon(z)=\tau\log\max(|a-z|,\epsilon)
\]
locally in $L^1$ by polynomial approximation in the squared singular values, moment convergence and bounded convergence. As $\epsilon\downarrow0$, $u_\epsilon$ decreases to $u$ locally in $L^1$ by local integrability of the Brown potential. Also $\Opt_{A_n}\le V_{n,\epsilon}+(k_n/n)\log(1+1/\epsilon)$. Hence the positive part of $\Opt_{A_n}-u$ tends to zero locally in $L^1$. If the first assertion holds, the attainable potential converges to $u$ and bounds $\Opt_{A_n}$ below. Corollary~\ref{I:families} now gives both random conclusions. Conversely fix a realization in the probability-one event.

For the simultaneous assertion choose $t_n\downarrow0$ so slowly that $V_{n,t_n}\to u$ locally in $L^1$ for each sequence, using its own limit. At the cutoff $1/j$ wait until the error relative to $u_{1/j}$ is below $1/j$ on the disk of radius $j$ for the first $j$ sequences at every subsequent size. Put $k_n=\lceil n/\sqrt{\log(1/t_n)}\rceil\wedge n$ for $t_n<1$. On a fixed disk of radius $R$, write $H_n=\log(R+2)-\Pot_{A_n}$. Its $L^2$ norm is bounded uniformly since it is the average of translates of a locally square-integrable logarithm by points in the unit disk. The positive part of $V_{n,t_n}-\Opt_{A_n}$ is at most $H_n$ and can be positive only if more than $k_n$ singular values are below $t_n$. There $H_n\ge (k_n/n)\log(1/t_n)$. The integral of the positive part is thus at most
\[
          \frac{\|H_n\|_2^2}{(k_n/n)\log(1/t_n)}\longrightarrow0 .
\]
The upper bound already proved and a countable intersection finish the argument.
\end{proof}

\section{The price of choosing the perturbation first}
The best perturbation at a point uses both singular bases. The following lower bound quantifies the loss when the law is fixed in advance. Consider three classes of random outputs, with parameters chosen independently of $A$:
\[
 A+E,\quad A+F,\quad VA,
 \qquad F\ge0,\quad V^*V=I .
\]
In each case $E,F,V-I$, respectively, have rank at most $k$ and norm at most $t$. Use the same unrestricted benchmark \eqref{I:opt} in every class.
\begin{maintheorem}\label{I:sharp}
If $1\le k=o(n)$ and $\log(1/t)=o(n/k)$ with $0<t\le1$, then in each of the three classes
\[
 \inf_{\text{laws}}\ \sup_{\|A\|\le1}\ \E\diamE(A,X)
            \sim \frac{k}{n}\log(n/k).
\]
Both laws in Theorem~\ref{I:projection} attain this leading value.
\end{maintheorem}
\begin{proof}\proofmark{sharp}
Integrating the tail gives the upper bound. For the lower bound let $A_0$ be the direct sum of $k$ nilpotent shifts with lengths $\ell$ or $\ell+1$, where $\ell=\lfloor n/k\rfloor$. Test the input $A=UA_0U^*$ for a Haar unitary $U$. Fix a realization of the law. In the coordinates of $A_0$, the absolute determinant ratio to $B=A_0-zI$ is
\[
             |\det(I+B^{-1}U^*LU)| .
\]
Here $L=E$ or $F$, and for a rotation $L=z(I-V^*)$ after left multiplication by $V^*$. In each case $\|L\|\le t$ on the unit disk.

Put $u_i=t/s_i$. Expanding by exterior powers yields
\begin{equation}\label{I:wedge}
 \E_U|\det(I+B^{-1}U^*LU)|
 \le\sum_{j=0}^k\frac{\binom{k}{j}}{\binom{n}{j}}e_j(u_1,\ldots,u_n)
 \le\prod_{i=1}^n(1+ku_i/n).
\end{equation}
Here $e_j$ is the elementary symmetric polynomial. To see the first bound, expand the two exterior powers into singular pairs. Each pair of terms contributes two matrix coefficients of $\bigwedge^j U$. For unit vectors each coefficient has second moment $1/\binom nj$ by invariance under diagonal phases and coordinate permutations, which make the averaged rank-one projector scalar. Cauchy--Schwarz gives the same bound on the mean absolute product. The trace norms of the two exterior powers are $e_j(1/s_i)$ and at most $\binom kj t^j$. The second bound follows factor by factor in the ratio of the binomials.

Fix $0<r<1$. In each block the vector $(1,z,\ldots,z^{h-1})$ in length $h$ gives a singular value at most $r^\ell$ for $|z|\le r$. All other singular values are at least $1-r$ by restriction to the complement of the first coordinate. For large $n$ the first $k$ values of $u_i$ are therefore at least $n/k$ uniformly off zero on this disk. For them $(1+ku_i/n)/(1+u_i)\le2k/n$. The remaining product on the right of \eqref{I:wedge} is at most $\exp(k/(1-r))$. Jensen's inequality for the logarithm now gives
\[
 n\E_U(\Opt_A(z)-\Pot_X(z))\ge k\log(n/k)-O_r(k).
\]
Average over the perturbation, integrate on the disk of radius $r$ and use nonnegativity elsewhere. The supremum dominates the input average. Divide by $k\log(n/k)$ and then let $r\uparrow1$.
\end{proof}

\section{All radii of a weighted shift}\label{I:sec:paths}
Let $T_n$ have entries $w_j$ at $(j,j+1)$ for $1\le j<n$ and zeros elsewhere, with $|w_j|\le1$. Zero weights split the shift into blocks. Allow every rank budget $0\le k_n\le n$ and $0<t_n\to0$. Write $h_n=\log(1/t_n)$ and discard finitely many indices so $h_n>1$.

Choose up to $k_n$ disjoint nonempty integer intervals $I=[a,b]$ in $\{1,\ldots,n\}$. An interval earns its number of vertices and pays for one changed direction and for each edge inside it. With $-\log0=\infty$, set
\[
 c(I)=h_n+\sum_{j=a}^{b-1}-\log|w_j|,\quad
 c(\mathcal I)=\sum_{I\in\mathcal I}c(I),\qquad
 l(\mathcal I)=\sum_{I\in\mathcal I}|I|.
\]
Define the convex function
\begin{equation}\label{I:pack}
 F_n(L)=\frac1n\max_{\mathcal I}\{L l(\mathcal I)-c(\mathcal I)\},
 \qquad L\ge0.
\end{equation}
The empty choice has value zero. For a matrix $X$ write
\[
 H_X(L)=\int \log^+(e^L|\lambda|)\,d\mu_X(\lambda).
\]
Its right derivative gives the mass at radii at least $e^{-L}$. Davies and Hager \cite[Theorem 11]{dh} reduce a fixed corner perturbation to an equation for the roots of a polynomial. Feldheim, Paquette and Zeitouni \cite{fpz} treat additive Gaussian noise for matrices in Jordan form. Here the perturbation may be chosen, and the best arrangement of intervals can change with the radius.

\begin{figure}[!htb]\centering
\begin{tikzpicture}[x=.94cm,y=.94cm,>=Latex]
\begin{scope}[shift={(0,0)}]
\foreach \i in {0,...,6}{\fill[navy] (\i,2.4) circle(1.85pt);\fill[navy](\i,.65)circle(1.85pt);}
\foreach \i in {0,1,3,4,5}{\draw[sea,very thick,->](\i+.10,2.4)--(\i+.90,2.4);}
\draw[rust,thick,dashed,->](2.12,2.4)--node[above]{$e^{-3}$}(2.88,2.4);
\draw[navy,very thick,->] (2,2.29) to[bend left=39] node[below]{$t$} (0,2.29);
\draw[navy,very thick,->] (6,2.29) to[bend left=32] node[below]{$t$} (3,2.29);
\foreach \i in {0,...,5}{\ifnum\i=2\else\draw[sea,very thick,->](\i+.10,.65)--(\i+.90,.65);\fi}
\draw[rust,thick,dashed,->](2.12,.65)--node[above]{$e^{-3}$}(2.88,.65);
\draw[navy,very thick,->] (6,.53) to[bend left=26] node[below]{$t$} (0,.53);
\node at (3,3.31){Two intervals cost $2h$};
\node at (3,-.94){One interval costs $h+3$};
\end{scope}
\begin{scope}[shift={(7.25,-.35)}]
\draw[gray,->](0,0)--(6,0) node[right]{$L$};
\draw[gray,->](0,0)--(0,4) node[above]{$7F$};
\draw[navy,line width=1.1pt](0,0)--(2,0)--(2.667,.48)--(5.24,3.723);
\draw[sea,dashed] (2.667,.48)--(5.35,2.412);
\draw[rust,dotted,thick](2.2857,0)--(2.667,.48);
\node[sea,anchor=west]at(4.1,1.21){$4L-2$};
\node[navy,anchor=east]at(4.15,3.11){$7L-4$};
\node[below]at(1.92,0){$\tfrac12$};
\draw[thin](2.667,0)--(2.667,.48);
\node[below]at(2.82,0){$\tfrac23$};
\end{scope}
\end{tikzpicture}
\caption{A seven-vertex shift with one weak edge and all other weights one. Arrows show row-to-column choices in a determinant term. With two changes allowed and $h=2$, the four-vertex interval first becomes profitable at $L=1/2$. At $2/3$ the three-vertex interval joins it. Paying for the weak edge would cost more than a second change.}\label{I:fig:packing}
\end{figure}

\begin{maintheorem}\label{I:paths}
For every fixed $M>0$ and all outputs $X=T_n+E$ with $\rank E\le k_n$, $\|E\|\le t_n$,
\[
 H_X(L)\le F_n(L)+o(1)\qquad(0\le L\le M)
\]
uniformly in $X$ and $L$. A single rotation $X_n=W_nT_n$ satisfies
$\sup_{0\le L\le M}|H_{X_n}(L)-F_n(L)|\to0$ almost surely for every $M$. One can use rank $k'_n=\min(k_n,\lfloor n/\sqrt{h_n}\rfloor)$ and angle $|\omega_n-1|=t_n$.

Along every subsequence on which $F_n\to F$ locally uniformly, these rotated laws converge almost surely to the rotation-invariant probability on the closed disk with mass $F'_+(L)$ at radii at least $e^{-L}$ for $L>0$. Its logarithmic potential dominates that of every attainable weak limit along that subsequence, almost everywhere.
\end{maintheorem}
\begin{proof}\proofmark{paths}
At $|z|=e^{-L}$ expand the determinant in complementary minors of $E$ and $T_n-zI$. A minor of $E$ of order $m$ has modulus at most $t_n^m$ and vanishes for $m>k_n$. A minor of the bidiagonal pencil has at most one nonzero matching, since its bipartite graph is a path. A run of superdiagonal choices from row $a$ through row $b-1$ leaves column $a$ and row $b$ to the perturbation. Indeed each interior column is taken, and row $b$ cannot use its diagonal. At the start of the run, column $a$ is unused. The remaining uncovered vertices give singletons at which both row and column were deleted. Thus a term with $m$ deleted rows has $m$ disjoint intervals. Relative to $|z|^n$ its modulus is bounded by
$\exp(Ll(\mathcal I)-c(\mathcal I))$.
For $m\le k'_n$ there are at most $\sum_{m\le k'_n}\binom nm^2=\exp(o(n))$ terms. If $k'_n<k_n$, the total relative bound above that cutoff is at most $4^n\exp(nM-n\sqrt{h_n})$.

Conversely, each maximizing family for $0\le L\le M$ eventually uses at most $k'_n$ intervals, since $m h_n\le nM$ for any profitable family. Close its intervals with entries of modulus $t_n$ at $(b,a)$, one per interval, with the phases chosen to add the two determinant terms in modulus in each diagonal block. For a singleton choose a diagonal entry. The perturbation has distinct rows and columns. The resulting block upper triangular determinant realizes at least the selected term. Thus at every point of the annulus, for either the full or the reduced rank,
\begin{equation}\label{I:optcurve}
               \Opt_{T_n}(z)=-L+F_n(L)+o(1).
\end{equation}
Here the optimizer on the left may depend on $z$.

By the circle mean formula $H_X(L)=L+\int_0^{2\pi}\Pot_X(e^{-L+i\theta})\,d\theta/(2\pi)$. The upper bound follows. Corollary~\ref{I:families} for the reduced rank shows that the circle averages for the one rotation attain this upper bound in $L^1([0,M])$ almost surely, by polar coordinates. Both $H_X$ and $F_n$ are 1-Lipschitz, so convergence is uniform.

If $F_n$ converges along a subsequence, the limiting potential on every compact subannulus of the disk is radial by \eqref{I:optcurve} and the area estimate. Outside the closed disk it is $\log|z|$ since the rotation gives a contraction and changes each normalized power trace by $o(1)$. Every subsequential weak limit has this same potential almost everywhere, hence is unique by the distributional Laplacian and is rotation invariant. Its radial masses follow by right differentiation. For any other convergent sequence of admissible perturbations, its potentials converge locally in $L^1$ by the truncation argument above, and \eqref{I:optcurve} bounds them above. Outside the disk its positive complex moments also vanish by telescoping, so the two potentials there agree.
\end{proof}

\section{Which limiting laws can be prescribed?}
Let $\mathcal Z$ be the probability measures on the closed unit disk satisfying
\[
               \int z^j\,d\mu(z)=0 \qquad(j=1,2,\ldots).
\]
This class contains nonradial laws. Write $\sigma$ for normalized circle measure and $\sigma_a$ for harmonic measure on the circle viewed from $0<a<1$. Then $\sigma+q(\delta_a-\sigma_a)$ belongs to $\mathcal Z$ for $0\le q\le(1-a)/(1+a)$, since the Poisson density is bounded by $(1+a)/(1-a)$.

For the weighted shifts and budgets above put
\begin{equation}\label{I:fraction}
 p=\lim_{\epsilon\downarrow0}\liminf_{n\to\infty}
       \max_{c(\mathcal I)\le\epsilon n} l(\mathcal I)/n .
\end{equation}
All families still have at most $k_n$ intervals. This number measures how much of the shift can be covered with total cost $o(n)$.

\begin{maintheorem}\label{I:alllaws}
Every attainable weak limit lies in $\mathcal Z$ and gives the unit circle mass at most $p$. Conversely for every $\mu\in\mathcal Z$ the law
\[
                        (1-p)\delta_0+p\mu
\]
is attainable. One may use $W_nT_n$ with $W_n=I+(\omega_n-1)P_n$, $|\omega_n-1|=t_n$ and a deterministic orthogonal projection of rank at most $k_n$. Alternatively one may add $t_nP_n$ with another such projection. When the weights are real and $\mu$ is invariant under complex conjugation, the positive addition can be real. The following are equivalent.
\begin{enumerate}
\item the uniform circle law is attainable by any allowed perturbations,
\item $p=1$,
\item every member of $\mathcal Z$ is attainable with the positive factor $|T_n|$ unchanged.
\end{enumerate}
\end{maintheorem}

We first show how to prescribe most of the roots of one block. The difficulty is that a small perturbation forces many coefficients of the characteristic polynomial to be small at once.

\begin{lemma}\label{I:completion}
Suppose $S$ is a weighted shift of length $b\to\infty$ with weights of modulus at most one and
\[
         h+\sum_{j<b}-\log|w_j|=o(b),\qquad h=\log(1/t)>0.
\]
For any $\mu\in\mathcal Z$ and any $|\omega|=1$ with $|\omega-1|=t$, one can choose unit vectors $v$ so that the laws of $(I+(\omega-1)vv^*)S$ tend to $\mu$.
\end{lemma}
\begin{proof}\proofmark{completion}
Fix $0<r<1$ and $0<\delta<1$. Let $m=\lfloor(1-\delta)b\rfloor$, $l=b-1-m$. Take $m$ points $\lambda_i$ in the disk of radius $r$ approximating the law of $rz$ for $z\sim\mu$ in empirical distribution. Put $G(u)=\prod_{i=1}^m(1-\lambda_i u)$ and fix $1<R<1/r$. Uniformly on $|u|\le R$,
\[
       m^{-1}\log G(u)=-\sum_{j\ge1}\frac{u^j}{j}
                         \frac1m\sum_i\lambda_i^j \longrightarrow0
\]
by the moment condition and the summable majorant $(Rr)^j/j$. Use the logarithm with value zero at zero. For the coefficient norm $\|\sum a_j u^j\|_1=\sum |a_j|$, Cauchy's estimates bound both $\|G\|_1$ and $\|1/G\|_1$ by $\exp(o(b))$. Truncate $1/G$ after degree $l$ to $D_l$. Then
\[
        G D_l=1+\sum_{j=1}^{b-1} c_j u^j,\qquad
        \sum |c_j|\le\exp(o(b)) R^{-l}.
\]
Reversing the product to $z^bG(1/z)D_l(1/z)$ retains all $m$ prescribed roots, including zeros by using the factor $z^mG(1/z)$.

It remains to realize these coefficients. For $v=(1,x_1,\ldots,x_{b-1})^{\mathsf T}/\sqrt{1+\|x\|_2^2}$ the determinant lemma gives
\[
 \det(zI-(I+(\omega-1)vv^*)S)
   =z^b\left(1+(1-\omega)\sum_{j=1}^{b-1}z^{-j}v^*S^jv\right).
\]
Write $d_j=c_j/(1-\omega)$ and $D=\diag(w_1,w_1w_2,\ldots,\prod_{i<b}w_i)$. The required equations are
\[
        Dx+N(x)=(1+\|x\|_2^2)d,\qquad
 N_j(x)=\sum_{i=1}^{b-1-j}\bar x_i x_{i+j}\prod_{a=i+1}^{i+j}w_a .
\]
In $\ell^1$ the quadratic term has norm at most $\|x\|_1^2$ and Lipschitz constant at most $2s$ on the ball of radius $s$. Put $M=\|D^{-1}\|_{1\to1}\le\exp(o(b))$. Now $\|d\|_1\le\exp(-\delta b\log R+o(b))$. If $d=0$ take $x=0$. Otherwise on the ball of radius $s=2M\|d\|_1$, the map $x\mapsto D^{-1}((1+\|x\|_2^2)d-N(x))$ takes the ball into itself and has Lipschitz constant at most $2Ms(1+\|d\|_1)=o(1)$. This gives the required vector.

The other roots all lie in the closed unit disk by contractivity. Their fraction is at most $\delta+1/b$. Let $r$ increase to one and $\delta$ decrease to zero by a diagonal choice. The construction is uniform over blocks whenever the displayed cost divided by their length tends uniformly to zero, since the point lists can be fixed for each length, $r$ and $\delta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:alllaws}]\proofmark{alllaws}
The norm and power traces give membership in $\mathcal Z$. If $X_n$ has limit law $\rho$, then for $L>0$
\[
 \rho(\partial\DD)\le \lim_n H_{X_n}(L)/L
 \le\liminf_n \max_{c(\mathcal I)\le nL} l(\mathcal I)/n .
\]
Indeed every optimizer in \eqref{I:pack} has cost at most $nL$. Send $L$ to zero.

Conversely choose $\epsilon_n\downarrow0$ slowly so that some families of cost at most $n\epsilon_n$ cover at least $(p-o(1))n$ vertices. Trim intervals from their ends or discard them until the covered proportion tends to $p$. Discard also intervals with $c(I)/|I|>\sqrt{\epsilon_n}$, losing at most $\sqrt{\epsilon_n}n$ vertices. Every retained length tends uniformly to infinity because $c(I)\ge h_n$. Apply Lemma~\ref{I:completion} on each retained interval with the same phase, taking the orthogonal direct sum of the rank-one projections and zero elsewhere. The result times $T_n$ is block upper triangular even across the interval boundaries. The uncovered diagonal blocks are nilpotent. Counting the eigenvalues gives the assertion for rotations.

For the positive addition, use the same blocks. The trace of the change fixes the first coefficient, so we reserve one degree for it. In the proof of Lemma~\ref{I:completion} use
\[
       (1-tu)G(u)D_l(u)=1-tu+\sum_{j=1}^{b-1} a_{j+1}u^{j+1}.
\]
Eventually $l\ge1$, so the linear term is as written. The sum of the absolute values of the remaining coefficients is at most $(1+t)\exp(o(b))R^{-l}$. The determinant lemma now gives
\[
 z^{-b}\det(zI-S-tvv^*)=1-t/z-t\sum_{j=1}^{b-1}z^{-j-1}v^*S^jv.
\]
Apply the same contraction with $d_j=-a_{j+1}/t$. All prescribed roots remain and the others have modulus at most $1+t$. For a conjugation-invariant law, take the point list in conjugate pairs, adding one zero for odd $m$. This gives the same weak approximation. With real weights the contraction preserves real vectors. The direct sum of these additions gives the asserted projection.
\end{proof}

\begin{corollary}\label{I:jordan}
For $J_n$, a perturbation of rank at most one and allowed norm $t_n\to0$ realizes every law in $\mathcal Z$ if and only if $\log(1/t_n)=o(n)$. For direct sums of shifts of arbitrary lengths $l_{1,n}\ge l_{2,n}\ge\cdots$, padded by zeros, assume $k_n\log(1/t_n)=o(n)$. Then the attainable laws are precisely
\[
        (1-p)\delta_0+p\mu,\qquad \mu\in\mathcal Z,\qquad
        p=\liminf_n n^{-1}\sum_{j\le k_n} l_{j,n}.
\]
In both cases one may require the change to be positive semidefinite or require preservation of the positive factor. For real perturbations the only further restriction in either version is invariance of the law under complex conjugation.
\end{corollary}
\begin{proof}\proofmark{jordan}
The lower bound for the multiplicity of zero is a special case of Moro and Dopico \cite[Theorem 2.1]{md}. We give a short dimension argument here. For the single block use \eqref{I:fraction}. For the direct sum the $k_n$ longest blocks give the largest possible coverage. To see why a zero atom is forced, let $R=\operatorname{im}E$ and $V=\sum_{j\ge0}T_n^jR$. The operator induced by $T_n+E$ on the quotient by $V$ is nilpotent. For any integer $s\ge0$,
\[
 \dim V\le k_ns+\rank T_n^s=k_ns+\sum_i(l_{i,n}-s)_+ .
\]
Choose $s=l_{k_n,n}$ for $k_n>0$. The upper bound becomes the sum of the $k_n$ largest lengths. For rank zero the claim is immediate. Along a subsequence attaining the lower limit, the zero mass is therefore at least $1-p-o(1)$. Pass to the limit on the closed singleton. Removing the required atom leaves the vanishing moments unchanged. The converse follows from Theorem~\ref{I:alllaws}.

For the real assertion it remains to preserve the positive factor. A small real rotation cannot have rank-one difference from the identity. Instead reflect in a vector nearly perpendicular to the range. On a whole Jordan block $S=J_b$, let $v$ be the reverse of the real vector $(1,x)^{\mathsf T}/\sqrt{1+\|x\|_2^2}$. Reversal transposes $S$, and a real quadratic form is unchanged by transpose. Hence the construction of Lemma~\ref{I:completion} applies with $d_j=c_j/2$ and $\omega=-1$, using the conjugate pairs above. Here we use only the coefficient argument of that lemma. The reflection $I-2vv^{\mathsf T}$ differs from the identity by norm two, but
\[
      \|2vv^{\mathsf T}S\|=2\|v^{\mathsf T}S\|
       \le 2\|x\|_1 \le \exp(-\delta b\log R+o(b))\le t_n
\]
whenever $h_n/b\to0$, for fixed $r,\delta$. The last row of $S$ vanishes. The same diagonal choice then gives the desired real approximation.

Use only whole blocks. Among the longest $k_n$ discard those of length less than $h_n/\epsilon_n$, where $\epsilon_n\downarrow0$ and $k_n h_n/(n\epsilon_n)\to0$. Their total length is $o(n)$. If the retained fraction is $p_n$ and $p>0$, use the law $\mu$ on these blocks when $p_n\le p$ and otherwise use $(p/p_n)\mu+(1-p/p_n)\delta_0$. Since $\liminf p_n=p$, this gives the required limit. The point lists for these mixtures can be obtained by padding lists for $\mu$ with zeros. Their lengths before padding are at least $pm-O(1)$, so the moment estimates hold uniformly. For $p=0$ take no changes. Real characteristic polynomials give necessity.
\end{proof}

\begin{corollary}\label{I:univalent}
Let $f$ be a polynomial of degree $d$ which is one-to-one on a neighborhood of the closed unit disk. Suppose $t_n\to0$ and $\log(1/t_n)=o(n)$. The weak limits of eigenvalue laws of $f(J_n)+E_n$, $\|E_n\|\le t_n$, are precisely the probabilities on $f(\overline{\DD})$ with $j$th complex moment $f(0)^j$ for every positive $j$. Rank at most $d$ suffices.
\end{corollary}
\begin{proof}\proofmark{univalent}
Outside the image, the inverses of $f(J_n)-zI$ are bounded locally uniformly by the convergent Taylor series of $1/(f(w)-z)$ on a slightly larger disk. Power traces give the moments. The inverse of $f$ is holomorphic near the image, whose complement is connected by the Jordan curve theorem. Polynomial approximation by Runge's theorem applied to powers of this inverse puts the pulled-back measure in $\mathcal Z$. Apply Corollary~\ref{I:jordan} with budget $t_n/(1+\sum_j j|f_j|)$ for $f(z)=\sum f_jz^j$. Telescoping bounds the change after applying $f$ by $t_n$ in norm. Its image lies in the span of the first $d$ iterates of the rank-one range under the perturbed shift. Spectral mapping gives the desired law.
\end{proof}

\begin{research}\label{question-1}
For weighted shifts, when does a law attainable by rank $k_n$ additive perturbations of norm $t_n$ remain attainable by unitary left multiplication with the same rank and norm budgets? In particular, can the angular law change the answer at a fixed exponential rate?
\end{research}

\section{Stationary weights and exponentially small changes}
For a stationary ergodic sequence of complex weights with $|w_j|\le1$ put
\[
       \rho=\exp(\E\log|w_1|),\qquad \exp(-\infty)=0.
\]
Use the first $n-1$ weights in $T_n$. All assertions below hold for almost every sample, with the perturbations allowed to depend on the sample. Write $\sigma_R$ for uniform measure on $|z|=R$, including $\sigma_0=\delta_0$.

\begin{maintheorem}\label{I:ergodic}
Suppose $0<t_n\to0$ and $n^{-1}\log(1/t_n)\to c\in[0,\infty]$. Allow changes of norm at most $t_n$, of any rank.
\begin{enumerate}
\item Every limiting law is supported on $|z|\le\rho e^{-c}$ and has vanishing positive complex moments. A Haar rank-one rotation as in Theorem~\ref{I:law} gives $\sigma_{\rho e^{-c}}$ almost surely.
\item For $c=0$ these support and moment conditions characterize all attainable laws. Rank at most one suffices, with either an unchanged positive factor or a positive addition.
\item If $0<c<\infty$ and $\rho>0$, a single eigenvalue tending in modulus to $\rho e^{-c}$ forces convergence of the whole law to $\sigma_{\rho e^{-c}}$ along the same sequence.
\end{enumerate}
For real weights both choices in part 2 can be made real for every conjugation-invariant target.
\end{maintheorem}

The circle at $c=0$ agrees with the Brown measure calculation of Dykema and Schultz \cite[Theorem 5.4]{ds} for the ergodic crossed product. Indeed one may remove the phases of each finite shift by diagonal unitary conjugation. In the two-sided stationary process a word with nonzero net shift has trace zero, while a balanced word has the expectation of its diagonal product as trace. The finite traces have these limits by the ergodic theorem, with only boundedly many boundary terms for each word. In the crossed product the shift unitary is Haar and the conditional geometric mean is the constant $\rho$. The theorem also describes the possible departures from this circle.

\begin{proof}\proofmark{ergodic}
Let $X_n=T_n+E_n$. Power traces give the moment condition. First we prove the support bound $\rho$ without imposing a rate. For positive integers $m,j$, Weyl's majorant theorem applied to $X_n^m$ gives
\[
 \int |z|^j\,d\mu_{X_n}(z)
 \le \frac1n\sum_{i=1}^n\sigma_i(X_n^m)^{j/m}
 \longrightarrow \E |w_1\cdots w_m|^{j/m}.
\]
Indeed $\|X_n^m-T_n^m\|\to0$ for fixed $m$, and the singular values of $T_n^m$ are consecutive products in modulus together with zeros. Apply the ergodic theorem simultaneously for the countable tests. As $m\to\infty$, the right side tends to $\rho^j$ by the ergodic theorem for the logarithms and bounded convergence. For infinite negative mean first truncate the logarithms below and then lower the cutoff. Let $j\to\infty$ after passing to a weak limit. This proves the bound, including the case $\rho=0$.

Suppose $\rho>0$ and use $S_n=T_n/\rho$. With probability one the weights are nonzero, and
\[
 M_n=\max_{0\le i\le n-1}\left|\sum_{a=1}^i\log(|w_a|/\rho)\right|=o(n)
\]
by convergence of the arithmetic means. Thus every consecutive product of the scaled weights has modulus between $e^{-2M_n}$ and $e^{2M_n}$. We record the two implications of this estimate.

\emph{Realizing small coefficients.}
In the proof of Lemma~\ref{I:completion}, $D^{-1}$ now has norm at most $e^{2M_n}$, and the bounds on $N$ and its Lipschitz constant acquire at most the same factor. The contraction still works whenever $\|d\|_1$ is exponentially small with a fixed positive exponent. The resulting $\|x\|_1$ is exponentially small as well. In particular for $c=0$ apply the root construction on $S_n$ to the dilated target under $z\mapsto z/\rho$, using parameter $t_n$ for the rotation and $t_n$ for the positive addition before scaling back. The other roots stay bounded by $1/\rho+1$. The rotation costs at most $t_n$ after scaling back and the addition costs $\rho t_n$. For real weights use conjugate pairs and, for the reflection, apply the argument with the reversed weights. Their consecutive products satisfy the same bounds. The last row is zero, so the norm estimate for the change still holds. This proves part 2.

\emph{Coefficients forced by the budget.}
For $0<c\le\infty$ write
\begin{equation}\label{I:smallpoly}
 p_n(z)=\det(zI-X_n/\rho)=z^n+q_n(z),\qquad
 \limsup_n\frac1n\log\sup_{|z|\le1}|q_n(z)|\le-c .
\end{equation}
Indeed the complementary-minor expansion with $m\ge1$ deleted rows is bounded on that disk by
$\binom nm^2(t_n/\rho)^m e^{2mM_n}$, since at most $m$ runs use superdiagonal entries. Sum the geometric majorant with ratio $n^2(t_n/\rho)e^{2M_n}$. This proves \eqref{I:smallpoly}. On every circle of radius strictly between $e^{-c}$ and one the leading monomial dominates eventually. Rouch\'e's theorem bounds even the largest modulus, proving the claimed support.

If $0<c<\infty$ and $p_n(z_n)=0$ with $|z_n|\to e^{-c}$, put $b_n=\|q_n\|_{\infty,\overline{\DD}}$. Then $b_n^{1/n}\to e^{-c}$ since $|q_n(z_n)|=|z_n|^n$. The nonnegative superharmonic function
\[
         v_n(z)=n^{-1}\log(b_n/|q_n(z)|)
\]
satisfies $v_n(z_n)\to0$. Compose with a disk automorphism sending zero to $z_n$ and use the disk mean inequality. The Jacobians are bounded uniformly since $z_n$ stays in a compact subdisk. Thus $v_n\to0$ in $L^1(\DD)$. On compact subsets of $|z|<e^{-c}$ the monomial is exponentially smaller than $q_n$ outside sets of area tending to zero. Outside this circle and inside the unit disk it dominates $q_n$. Hence $n^{-1}\log|p_n|$ tends in measure locally off the circle in the disk to $\max(\log|z|,-c)$. The potential of each subsequential weak limit agrees there almost everywhere by local $L^1$ convergence. Taking its Laplacian inside the disk identifies the whole mass. This proves part 3.

Finally take $k_n=1$ in Theorem~\ref{I:paths}. If $\rho>0$ and $c<\infty$, the single full interval and the empty family, together with the consecutive product bound, give $F_n(L)\to (L+\log\rho-c)_+$. The maximizing limit is therefore $\sigma_{\rho e^{-c}}$. When $\rho=0$ or $c=\infty$ the support bound suffices.
\end{proof}

At exponential rates the outer support alone no longer describes the possible laws. For rotation-invariant measures there is just one more condition.

\begin{maintheorem}\label{I:radial}
Assume the setting of Theorem~\ref{I:ergodic} with $\rho>0$ and $0<c<\infty$. Let $\mu$ be rotation invariant with outer support radius $R>0$ in the closed disk of radius $\rho$. Then $\mu$ is attainable if and only if
\begin{equation}\label{I:edgeatom}
             \mu\{|z|=R\}\log(\rho/R)\ge c .
\end{equation}
A change of rank at most one suffices, either preserving all singular values or positive semidefinite. Both versions can be real for real weights. The law $\delta_0$ always occurs.
\end{maintheorem}

\begin{figure}[!htb]\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex]
\draw[gray,->](-5.1,0)--(.85,0) node[right]{$x=\log r$};
\draw[gray,->](0,-3.65)--(0,.34);
\draw[gray,dashed](-3.45,-3.45)--(0,0);
\draw[sea,very thick](-4.85,-2.825)--(-3.65,-2.825)--(-2,-2)--(0,0);
\draw[rust,thick,dashed](-2,-2)--(0,-1);
\draw[gray,dotted](-2,0)--(-2,-2)--(0,-2);
\draw[navy,very thick](-2,-2)--(0,0);
\fill[navy](-2,-2) circle(1.8pt);
\fill[rust](0,-1) circle(1.8pt);
\node[above]at(-2,0){$-d$};
\node[above]at(0,0){$0$};
\node[right,rust]at(0,-1){$-ad$};
\node[sea,above]at(-3.56,-2.49){$U(x)$};
\node[navy,left]at(-.75,-.64){$x$};
\node[rust]at(-.65,-2.69){slope $1-a$};
\draw[rust,->](-.63,-2.4)--(-.76,-1.48);
\begin{scope}[shift={(4,0)}]
\draw[sea,very thick](0,-1.8)circle(1.55);
\draw[navy,thick](0,-1.8)circle(.69);
\draw[gray,->](0,-1.8)--(1.55,-1.8);
\node[above]at(1.11,-1.8){$R$};
\node[sea]at(0,.12){mass $a$};
\node[navy]at(0,-3.75){interior mass $1-a$};
\end{scope}
\end{tikzpicture}
\caption{After division by $\rho$, the outer radius is $e^{-d}$. The left slope at the last corner is the mass inside the outer circle. Continuing that supporting line to zero gives the largest intercept of the interior pieces. The perturbation bounds the intercept by $-c$.}\label{I:fig:intercept}
\end{figure}

\begin{proof}\proofmark{radial}
Work after division by $\rho$ and put $d=\log(\rho/R)$, $a=\mu\{|z|=R\}$. Necessity of $d\ge c$ follows from Theorem~\ref{I:ergodic}. The limiting potential at $|z|=e^x$ equals
\[
 U(x)=\int\max(x,\log(|\lambda|/\rho))\,d\mu(\lambda).
\]
It is strictly above $x$ for $x<-d$, equals $x$ for $x\ge-d$, and has left slope $1-a$ at $-d$. Use the polynomials in \eqref{I:smallpoly}. For $x<-d$,
\[
   V_n(x)=n^{-1}\log\max_{|z|=e^x}|q_n(z)|\ \longrightarrow\ U(x).
\]
Indeed the circle mean of $n^{-1}\log|p_n|$ converges to $U(x)$ by the circle mean formula, since $\lambda\mapsto\max(x,\log(|\lambda|/\rho))$ is continuous. For the matching upper bound choose maximizing points of $|p_n|$ on the circle and pass to a convergent subsequence. Truncation of the logarithm below gives the upper bound $U(x)$ at the limiting point by rotation invariance. The monomial has strictly smaller exponent, so subtracting it leaves the limit unchanged.

By the three-circles theorem $V_n$ is convex and $\limsup V_n(0)\le-c$. Thus each secant of $U$ on $x<y<-d$, continued to zero, has intercept at most $-c$. Let first $y$ and then $x$ tend to $-d$. The resulting intercept $-ad$ proves \eqref{I:edgeatom}.

Conversely approximate the radial distribution by finitely many circles and possibly an atom at zero. Keep the outer circle and its mass fixed. For such a law the graph of $U$ is the maximum of the line $x$ and finitely many lines $s_i x+b_i$ of slopes $0\le s_i<1$. Every $b_i\le-ad$ since each line has value at most $-d$ at $-d$ and slope at most $1-a$. First shrink all nonzero radii by a common factor strictly less than one. This makes every such intercept strictly less than $-c$, including when equality held in \eqref{I:edgeatom}. Use the slopes and intercepts for this shrunken law.

Choose distinct integers $1\le j_i\le n-2$ with $j_i/n\to s_i$. Set
\[
             p_n(z)=z^n+\sum_i e^{n b_i} z^{j_i}.
\]
For the positive addition include also $-t_n z^{n-1}$. Its exponent $x-c$ is below $x$. Off the finitely many transition circles and zero a single monomial dominates exponentially, so $n^{-1}\log|p_n|$ tends to the desired potential. All prescribed coefficients other than the leading term and the possible trace term have sum $o(t_n)$ by an exponential factor. The contraction in the proof of Theorem~\ref{I:ergodic} therefore realizes these polynomials on $S_n$ using precisely the two constructions there. In the rotation case the constant coefficient vanishes as required. The coefficients are real, so for real weights the reflection also works. Bounded support and local $L^1$ continuity of potentials identify every weak limit with the prescribed shrunken law. Undo the scaling by $\rho$ and take a diagonal sequence over the discretization and shrinkage.
\end{proof}

\section{Keeping the prescribed eigenvalues}
There is also a reduction for arbitrary angular distributions at exponential rates. It works before passing to the limit. One extra dimension allows a compulsory root at zero for a fixed positive factor, or a prescribed trace for a positive change.

\begin{maintheorem}\label{I:keep}
Let $S$ be a weighted shift of size $n+1$ with every nonempty consecutive product of its weights of modulus between $B^{-1}$ and $B$, $B\ge1$. Put
\[
 p(z)=z^n+\sum_{j=1}^n a_j z^{n-j},\qquad
 \eta=\sum_{j=1}^n|a_j|\le (256B^3)^{-1}.
\]
There are two changes of rank at most one with the following characteristic polynomials.
\begin{enumerate}
\item A unitary left multiple of $S$ has polynomial $zp(z)$ and differs from $S$ in norm by at most $2B^2\eta$.
\item With $t=128B^3\eta$, a matrix $S+t vv^*$ for a unit vector $v$ has polynomial $(z-a_1-t)p(z)$.
\end{enumerate}
Both can be real for real weights and coefficients. In particular if $p$ is the characteristic polynomial of $J_n+E$ and $n^2\|E\|\le1/512$, then on $J_{n+1}$ both changes keep all $n$ eigenvalues with multiplicities at norm cost at most $256n^2\|E\|$.
\end{maintheorem}
\begin{proof}\proofmark{keep}
For $\eta=0$ take no change. In the equations of Lemma~\ref{I:completion}, for a target vector $d$ of norm $u=\|d\|_1\le1/(32B^3)$ the map on the ball of radius $s=2Bu$ has Lipschitz constant at most $2Bs(B+u)<1/2$. Its value at zero has norm at most $s/2$. Indeed $\|D^{-1}\|\le B$ and each coefficient of the quadratic term has modulus at most $B$. Hence there is a solution with $\|x\|_1\le s$.

Apply this to the reversed weights and $d_j=a_j/2$. Reverse the coordinates of the resulting unit vector and conjugate them to obtain $v$. Reversal and transposition restore the original shift, and conjugation restores the order of the two vector factors, so $v^*S^jv=a_j/2$ for $1\le j\le n$. Hence $(I-2vv^*)S$ gives $zp(z)$, with change of norm at most $2B\|x\|_1$ by the zero last row.

For the second assertion set $\tau=a_1+t$. Then $|\tau|\le1$ and the coefficient after the leading term of $(z-\tau)p(z)$ is $-t$. The sum of the moduli of all remaining coefficients is at most $(1+|\tau|)\eta$. Negate these coefficients and divide by $t$ to obtain $d$. Its norm is at most $1/(64B^3)$. The positive addition construction in Theorem~\ref{I:alllaws} applies. All steps preserve real data.

For $J_n$, each complementary minor of $zI-J_n$ is zero or a signed monomial. Thus $\eta\le\sum_{m=1}^n\binom nm^2\|E\|^m\le 2 n^2\|E\|$. Take $B=1$.
\end{proof}

\section{The norm bound at the critical exponent}
The passage from size $n$ to size $n+1$ in Theorem~\ref{I:keep} costs little at a fixed exponential rate. A prescribed norm bound might still be smaller by a factor such as $e^{-\sqrt n}$. We recover this factor while keeping almost all the roots up to a common dilation.

\begin{lemma}\label{I:slack}
Let $0<c<\infty$, and let $p_n$ be monic of degree $n$, with sum of absolute values of nonleading coefficients at most $e^{-cn+o(n)}$. Given any $\epsilon_n\to0$, one can replace $p_n$ by a monic polynomial of the same degree with that sum at most $e^{-(c+\epsilon_n)n}$. After multiplying the original roots by a common $r_n\to1$, all but $o(n)$ remain, with multiplicities. Real polynomials admit real replacements.
\end{lemma}
\begin{proof}\proofmark{slack}
Write $P(u)=u^np_n(1/u)=\prod(1-\lambda_j u)$ and $\eta=\|P-1\|_1$, using the coefficient norm. All roots eventually lie in a fixed disk of radius less than one by Rouch\'e's theorem. Each fixed positive power sum tends to zero by Newton's identities.

Fix $0<\delta<1$ and $0<r<1$. Split $P=GB$, placing $m=\delta n+o(n)$ roots in $B$ so that both lists have normalized power sums tending to zero at every fixed positive order. For instance partition the disk into sets of diameter tending to zero, numbering $o(n)$, and take the fraction $\delta$ in each up to rounding. For real data do this separately for the real roots and for the representatives in the upper half-plane, taking their conjugates with them. The logarithm series used in Lemma~\ref{I:completion} gives $\|G\|_1,\|B\|_1\le e^{o(n)}$.

Replace $B$ by the Taylor polynomial $D$ of $1/G=B/P$ through degree $m$. Then $GD-1$ starts after degree $m$, and
\[
 \|GD-1\|_1\le\eta+\|G\|_1\|D-B\|_1
 \le\eta+\|G\|_1\|B\|_1\frac{\eta}{1-\eta}.
\]
Indeed the series of $1/P-1$ has norm at most $\eta/(1-\eta)$ by geometric summation. Reversing $G(ru)D(ru)$ at degree $n$ keeps the $n-m$ chosen roots multiplied by $r$, including zeros. Its nonleading sum is at most $r^{m+1}e^{-cn+o(n)}$. First hold $\delta,r$ fixed, then let $\delta\downarrow0$ and $r\uparrow1$ diagonally.
\end{proof}

\begin{corollary}\label{I:rates}
For the stationary shifts of Theorem~\ref{I:ergodic} with $\rho>0$ let $t_n\to0$ and
\[
                  c=\limsup_n n^{-1}\log(1/t_n)\in(0,\infty).
\]
Suppose that along all sizes a law is obtained from zero distributions of monic polynomials of degree $n$ with nonleading sum at most $e^{-cn+o(n)}$. Then its dilation by $\rho$ is attainable under the prescribed bounds $t_n$, at rank at most one with either the whole positive factor fixed or a positive addition. Real data admit real changes.
\end{corollary}
\begin{proof}\proofmark{rates}
Use $S=T_{n+1}/\rho$ and $B=e^{2M_{n+1}}$ from Theorem~\ref{I:ergodic}. Lemma~\ref{I:slack} makes the sum at most
$\min(1,t_{n+1}/\rho)/(256B^3)$ since $\log B=o(n)$ and $\log(1/t_{n+1})\le cn+o(n)$. Theorem~\ref{I:keep} applies. Restore the scale $\rho$. The extra root has mass $1/(n+1)$ and the common dilation tends to one. This proves the claim.
\end{proof}

\section{All limiting laws at exponential scale}\label{I:sec:all}
There is a geometric test even when the limiting measure has no rotational symmetry. In this section divide the eigenvalues by $\rho>0$. For a probability $\mu$ write $U(z)=\int\log|z-y|\,d\mu(y)$, $L(z)=\log|z|$. Let $K$ be its closed support with all bounded complementary components filled in. When $K$ is compactly contained in $\DD$, consider the condenser potential $W$ given by
\begin{equation}\label{I:boundarydata}
 W=0\ \text{on }K,\qquad W=1\ \text{on }\C\setminus\DD,\qquad
              \Delta W=0\ \text{in }\DD\setminus K.
\end{equation}
Require continuity on the plane. Such a function is unique by the maximum principle. It is subharmonic in the disk and superharmonic off $K$, by the mean inequalities at the two boundaries. Define the positive measure
\[
                 \kappa_K=\left.\frac1{2\pi}\Delta W\right|_{\DD}
\]
on $\partial K$, with the Laplacian taken in distributions. For a smooth boundary this is arclength times the derivative of $W$ along the normal pointing from $K$ into the annulus, divided by $2\pi$.

\begin{maintheorem}\label{I:condenser}
Let $0<t_n\to0$, $c=\limsup_n n^{-1}\log(1/t_n)\in(0,\infty)$ and $\rho>0$. Almost surely, the limiting eigenvalue distributions of $(T_n+E_n)/\rho$ for $\|E_n\|\le t_n$ are $\delta_0$ and exactly the probabilities $\mu$ with the following properties.
\begin{enumerate}
\item All positive complex moments vanish, $K\subset\{|z|\le e^{-c}\}$ and $0$ belongs to the interior of $K$.
\item The continuous solution to \eqref{I:boundarydata} exists and
\begin{equation}\label{I:massbound}
                            \mu\ \ge\ c\,\kappa_K .
\end{equation}
\end{enumerate}
Rank at most one suffices, with either $(T_n+E_n)^*(T_n+E_n)=T_n^*T_n$ or $E_n\ge0$. For real weights and real perturbations the only further condition is conjugation invariance. The bound on $K$ in part 1 follows also from the remaining conditions.
\end{maintheorem}

Condition \eqref{I:massbound} is local on the outer boundary. It is equivalent to subharmonicity on the plane of $U-cW$, since $\Delta U=2\pi\mu$ and $\Delta W$ off the disk is nonpositive. The proof uses the derivative of the quotient $p_n(z)/z^n$ to detect the entire boundary, including points at which the leading term cancels. Conversely the Riesz measure of $U-cW$ tells us where to place interpolation points.

\begin{figure}[!htb]\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex]
\fill[ice] (0,0) circle(2.06);
\draw[navy,thick] (0,0) circle(2.06);
\fill[white] (.33,0) ellipse (1.22 and .9);
\draw[sea,very thick] (.33,0) ellipse (1.22 and .9);
\draw[rust,thick,dashed,->] (.33,0) ++(0:1.4) arc (0:132:1.4 and 1.12);
\draw[rust,thick,dashed] (.33,0) ++(132:1.4 and 1.12) arc (132:360:1.4 and 1.12);
\node[rust] at (-1.31,.8){$\Gamma$};
\fill (0,0) circle(1.7pt);
\node[below] at (0,0){$0$};
\node at (.47,.44){$W=0$};
\node[navy] at (0,2.38){$W=1$};
\node at (0,-1.57){$\Delta W=0$};
\draw[gray!65] (2.7,-2.12)--(2.7,2.2);
\node[anchor=west] at (3.22,1.66){\textbf{Interpolation points}};
\node[anchor=west,sea] at (3.22,.92){On $K$};
\node[anchor=west] at (5.43,.92){$\mu-c\kappa_K$};
\node[anchor=west,navy] at (3.22,.15){On $\partial\DD$};
\node[anchor=west] at (5.43,.15){$-c\,\Delta W|_{\partial\DD}/(2\pi)$};
\node[anchor=west] at (3.22,-.75){Inside $\Gamma$, the polynomial retains the};
\node[anchor=west] at (3.22,-1.16){interpolation factor. Outside $\Gamma$,};
\node[anchor=west] at (3.22,-1.57){the monomial eventually dominates};
\node[anchor=west] at (3.22,-1.98){where $cW$ exceeds the contour error.};
\end{tikzpicture}
\caption{The two parts of the Riesz measure of $U-cW$. The contour runs just outside $K$. The small value of $W$ on the contour bounds the cost of the Cauchy integral in \eqref{I:interpolate}.}\label{I:fig:boundary}
\end{figure}

\subsection{Why the boundary must carry charge}
\begin{proof}[Proof of necessity in Theorem~\ref{I:condenser}]\proofmark{condenser}
Take a subsequence realizing the upper limit $c$. Apply the support and moment arguments of Theorem~\ref{I:ergodic} on this subsequence. In particular $U=L$ on the unbounded component $D$ of the complement of the support, by expanding at infinity and continuing harmonically away from zero. If zero belonged to $D$, harmonicity there would contradict this identity.

We record why $U=L$ also on $\partial K$ and why zero is interior for $\mu\ne\delta_0$. For $x\in\partial K$, connectedness of $D$ gives a point of $D$ at every sufficiently small distance $s$ from $x$. Thus
\[
 \log(|x|+2r)\ \ge\
 \int \left(\frac1r\int_r^{2r}\log\big||x-y|-s\big|\,ds\right)d\mu(y).
\]
The inner average differs from $\log\max(r,|x-y|)$ by a bounded amount, tending to zero for $y\ne x$. This follows by scaling by $r$ and integrating the logarithm on $[1,2]$. For $x=0$, division by $\log r$ and bounded convergence force $\mu\{0\}=1$. For $x\ne0$ upper semicontinuity gives $U(x)\ge L(x)$, hence no atom there. The displayed inequality gives the reverse bound on letting $r\downarrow0$.

Write $p_n$ as in \eqref{I:smallpoly}. The polynomial
\[
     R_n(z)=zp_n'(z)-np_n(z)=zq_n'(z)-nq_n(z)
\]
removes the leading term. Its normalized log modulus has, on a further subsequence, a subharmonic limit $v$ in local $L^1$, unless it tends locally uniformly to $-\infty$. Here and below the latter possibility is allowed provisionally. To see compactness directly, factor $R_n$ into a constant and factors $(z-b)/\max(1,|b|)$. The normalized logarithm of the absolute constant is bounded above by the unit circle mean formula and \eqref{I:smallpoly} with Cauchy's coefficient bounds. Pass to a limit of these constants on the logarithmic scale and of the root measures divided by $n$ on the Riemann sphere. The log modulus of the normalized factor varies continuously in local $L^1$ with $b$, including the value zero at infinity. Integrals of this continuous family converge in local $L^1$ by finite partitions of unity on the sphere. Truncating the kernels below and then decreasing to the limiting integral shows it is subharmonic. A zero polynomial on infinitely many indices would give $\mu=\delta_0$.

At every point,
\begin{equation}\label{I:vbound}
           v\le U,\qquad v(z)\le\log^+|z|-c .
\end{equation}
For the first bound, the upper limit of $n^{-1}\log|p_n(z_n)|$ for $z_n\to z$ is at most $U(z)$ by truncating the logarithm and using weak convergence. Apply Cauchy's derivative estimate on small disks, then shrink the disks. This gives the bound almost everywhere and hence everywhere by taking area means. The second follows coefficient by coefficient from \eqref{I:smallpoly}. The submean inequality also gives $\limsup n^{-1}\log|R_n(z_n)|\le v(z)$ whenever $z_n\to z$, by taking means on fixed disks and then shrinking them.

In $D$ the strong maximum principle gives $v<L$, since $U=L$ there and the second bound is strict near infinity. We claim $v=L$ at every point of $\partial K$. If $v<L$ there, a small disk about the point avoids zero and has
\[
             (p_n(z)/z^n)'=R_n(z)/z^{n+1}
\]
exponentially small uniformly, by the preceding upper limit. At one point of that disk in $D$, $p_n(z)/z^n$ tends to one. Indeed join the point to a point outside the closed unit disk by a fixed polygonal path in $D$. The derivative is exponentially small on this path, and \eqref{I:smallpoly} gives the assertion at its far end by the coefficient bounds. The quotient therefore tends to one throughout the small disk, contradicting that its centre belongs to $\supp\mu$. This proves the claim and excludes $v\equiv-\infty$.

We next justify continuity in \eqref{I:boundarydata} without any boundary regularity assumption. Take smooth compact neighborhoods $K_j\subset\DD$ decreasing to $K$, and solve the ordinary Dirichlet problems with $K_j$ in place of $K$. Such neighborhoods follow by smoothing the distance function and taking regular levels. Their potentials $W_j$ increase to a function $W$ harmonic in $\DD\setminus K$, zero on $K$, and continuous at the unit circle by comparison with $W_1$. Throughout $\DD\setminus K_j$, the maximum principle gives
\[
                    cW_j\le L-v .
\]
Indeed $v-L+cW_j$ is subharmonic with nonpositive boundary values by \eqref{I:vbound}. Throughout the disk near $\partial K$ this gives $0\le cW\le(L-v)_+$. At $x\in\partial K$ the averages of $(L-v)_+$ over shrinking disks about $x$ tend to zero since $v(x)=L(x)$, by upper semicontinuity and the submean inequality. Each $W_j$ satisfies the disk submean inequality, so their limit does too. For $|y-x|=s$ bound $W(y)$ by four times its average on the disk of radius $2s$ about $x$, using the disk of radius $s$ about $y$. Thus $W$ is continuous also at $K$.

Finally $h=U-cW$ is subharmonic in the interior of $K$ and off $K$, including across the unit circle. At a point of $\partial K$ it equals $v$ and dominates $v$ nearby by the comparison just proved and \eqref{I:vbound}. It is upper semicontinuous and satisfies the submean inequality there as well. Its Laplacian gives \eqref{I:massbound}.
\end{proof}

\subsection{Interpolation across the two boundaries}
\begin{proof}[Proof of sufficiency in Theorem~\ref{I:condenser}]\proofmark{interpolation}
Assume the conditions, using only compact containment of $K$ in $\DD$ for the radius bound. The function $h=U-cW$ is subharmonic, and $h=L-c$ outside the unit disk. Thus
\[
          h(z)=\int\log|z-y|\,d\nu(y)-c,\qquad
          \nu=\frac1{2\pi}\Delta h .
\]
Indeed the Riesz measure has total mass one by the normal derivative on any larger circle. After subtracting its potential the difference is entire harmonic and tends to $-c$ at infinity. The support of $\nu$ is contained in $K\cup\partial\DD$, as in Figure~\ref{I:fig:boundary}.

Choose $n-1$ points on $K\cup\partial\DD$ whose empirical laws tend to $\nu$. Take
\[
                  A_n(z)=e^{-cn}\prod_{j=1}^{n-1}(z-y_j).
\]
Then $n^{-1}\log|A_n|\to h$ locally in $L^1$, uniformly on compact sets avoiding $K\cup\partial\DD$. On the unit circle its supremum is at most $-c+o(1)$ by truncation, where $\log|z-y|$ is replaced by $\max(\log|z-y|,\log\epsilon)$ before passing to the limit.

Fix a small $\eta>0$. Let $\Gamma$ bound a smooth neighborhood of $K$ compactly inside the unit disk, oriented positively, with $cW<\eta$ on its closure. The contour avoids $K$. Along $\Gamma$ we have $U=L$, so $|\xi^n/A_n(\xi)|\le e^{n(\eta+o(1))}$. Define
\begin{equation}\label{I:interpolate}
 p_n(z)=z^n+e^{2\eta n}A_n(z)
 -\frac{1}{2\pi i}\int_\Gamma
     \frac{\xi^n}{A_n(\xi)}\frac{A_n(\xi)-A_n(z)}{\xi-z}\,d\xi .
\end{equation}
The difference quotient makes the integral a polynomial of degree at most $n-2$. Put
\[
 B_n(z)=\frac{1}{2\pi i}\int_\Gamma
                \frac{\xi^n}{A_n(\xi)(\xi-z)}\,d\xi .
\]
Its modulus is at most $e^{n(\eta+o(1))}$ on compact sets disjoint from $\Gamma$. Cauchy's formula gives two distinct conclusions.
\begin{enumerate}
\item Inside $\Gamma$, $p_n=A_n(e^{2\eta n}+B_n)$. On $K$ its normalized log modulus therefore tends in $L^1$ to $U+2\eta$ with respect to area restricted to $K$.
\item Outside $\Gamma$, $p_n=z^n+A_n(e^{2\eta n}+B_n)$. On $|z|=1$ the difference from $z^n$ has modulus at most $e^{(-c+2\eta+o(1))n}$. On compact subsets of $\DD\setminus K$ with $cW>3\eta$ the normalized log modulus tends uniformly to $L$.
\end{enumerate}
The open set $\DD\setminus K$ is connected, since each point can be joined in the complement of $K$ to the circular collar inside $\partial\DD$. Hence $W>0$ there. Take $\eta\downarrow0$ diagonally, requiring the first estimate on $K$, the second on a compact exhaustion of $\DD\setminus K$, and the unit circle bound. Cauchy's coefficient estimates give nonleading sum at most $e^{-cn+o(n)}$. All zeros then lie in a fixed smaller disk by Rouch\'e's theorem. Each weak limit has potential $U$ almost everywhere in the unit disk by continuity of potentials in local $L^1$. Taking Laplacians proves convergence to $\mu$. This also forces the asserted radius bound.

For conjugation-invariant $\mu$, uniqueness makes $W$ and $\nu$ symmetric. Use conjugate pairs of points with one real point at zero if needed, and conjugation-symmetric neighborhoods. Reversing orientation under conjugation in \eqref{I:interpolate} gives real coefficients. Corollary~\ref{I:rates} finishes the proof with the prescribed norm bounds.
\end{proof}

The constructed polynomials also provide an inverse result on zeros. On the unit disk they are asymptotically extremal, since their supremum norms tend to one. The classical balayage theorem, recalled in \cite[Theorem 1.1]{ss}, forces the swept limit to be uniform on the unit circle. This gives the moment condition. The exponential bound on the difference from $z^n$ forces the further restriction \eqref{I:massbound} on the boundary of the smaller set $K$. It has the following equivalent formulation using only equal weights.

\begin{corollary}\label{I:powersums}
For $0<c<\infty$ the same class of normalized laws is characterized by the existence of equal-weight lists $z_{1,n},\ldots,z_{n,n}$ converging in empirical measure to $\mu$ with
\[
       \limsup_n\frac1n\log\max_{1\le j\le n}
         \left|\frac1n\sum_{i=1}^n z_{i,n}^j\right|\le-c.
\]
The real version uses lists closed under conjugation.
\end{corollary}
\begin{proof}\proofmark{powersums}
In the algebra of polynomials modulo $u^{n+1}$ with coefficient norm,
\[
       \log\prod_i(1-z_{i,n}u)
          =-\sum_{j=1}^n\frac{u^j}{j}\sum_i z_{i,n}^j .
\]
The maximum in the statement and the norm of the right side differ by at most a factor $n(1+\log n)$. The logarithm and exponential series compare that norm with the nonleading coefficient sum up to a factor two whenever either is sufficiently small. Now apply the construction in Theorem~\ref{I:condenser} in one direction and Corollary~\ref{I:rates} with the single Jordan block in the other.
\end{proof}

\begin{corollary}\label{I:offcentre}
In normalized coordinates, suppose $K$ is the disk $|z|\le R<1$ with $R>0$. Then the boundary condition is
\[
             \mu|_{\partial K}\ge\frac{c}{\log(1/R)}\sigma_R .
\]
For $0<b<R$ the largest possible atom at $b$, when $c\le\log(1/R)$, is
\[
                  \left(1-\frac c{\log(1/R)}\right)\frac{R-b}{R+b}.
\]
For the second example take $0<b<a<1$, $\psi(z)=(z-b)/(1-bz)$ and $K=\{|\psi(z)|\le a\}$. Harmonic measure on $\partial K$ viewed from zero is attainable precisely for
\[
                       c\le\frac{a-b}{a+b}\log(1/a).
\]
It has no mass on its outermost centred circle.
\end{corollary}
\begin{proof}\proofmark{offcentre}
In the centred annulus $W=\log(|z|/R)/\log(1/R)$, so differentiation gives the first formula. Sweep the mass in the open disk to its boundary by harmonic measure. The resulting law is $\sigma_R$ by the moments and uniqueness of Fourier coefficients. Each unit of mass at $b$ uses Poisson density with maximum $(R+b)/(R-b)$ relative to $\sigma_R$. The compulsory part of $\sigma_R$ already on the boundary gives the bound. It is attained by replacing the harmonic measure of the desired atom in $\sigma_R$ by the atom itself.

For the other disk compose the centred solution at radius $a$ with $\psi$. Conformal invariance transports $\kappa_K$ to $\sigma_a/\log(1/a)$, since the normal derivative and arclength factors cancel. The image of harmonic measure is the Poisson law at $-b$, of minimum density $(a-b)/(a+b)$. The moment identities follow by harmonic extension. The disk is off centre, so its boundary meets the circle of largest modulus in a single point.
\end{proof}

\begin{research}\label{question-2}
Does the integrated gain in \eqref{I:opt} tend to zero in probability for every matrix Laurent polynomial in independent uniform permutations after rescaling and with the successful budgets of Theorem~\ref{I:law}? This would identify the unperturbed law throughout the Laurent class.
\end{research}
\par\endgroup

\clearpage
\begingroup
\piece{II}{The additive optimum for arbitrary rank and norm budgets}{unitII}
\newcommand{\papercontents}{\par\medskip\noindent\begin{minipage}{\linewidth}\pdfbookmark[1]{Contents}{front-contents}\small\tableofcontents\par\removelastskip\end{minipage}\par\medskip}

\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\newcommand{\pfat}[1]{\hyperref[II:proof:#1]{\ref*{II:#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{II:proof:#1}\ignorespaces}

\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\ds}{\displaystyle}\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Tr}{\operatorname{Tr}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\st}{\,\colon\,}

\newcommand{\U}{\mathcal U}
\newcommand{\Ord}{\mathcal M}
\newcommand{\cut}{\mathcal V}
\newcommand{\la}{\lambda}
\newcommand{\nrm}[1]{\lVert#1\rVert}

\section{Which singular values can be changed?}
The nilpotent shift $J_n$ with ones on the superdiagonal has only the eigenvalue zero. Adding $t$ in the lower left corner changes its characteristic polynomial from $z^n$ to $z^n-t$. A single entry $t=1/n$ can therefore produce the uniform law on the unit circle. The required rank changes when the shift splits into many blocks.

Let $A$ be a complex $n$ by $n$ matrix. Write $s_1(z)\le\cdots\le s_n(z)$ for the singular values of $A-zI$. For $0\le k\le n$ and $t>0$ set
\begin{equation}\label{II:roof}
 \U_A(z)=\frac1n\log|\det(A-zI)|,\qquad
 \Ord_{k,t}(z)=\frac1n\left(\sum_{j\le k}\log(s_j(z)+t)+\sum_{j>k}\log s_j(z)\right).
\end{equation}
We use area measure $d^2z$ and identify locally integrable functions up to null sets.

\begin{figure}[!htb]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}[shift={(0,0)}]
\draw[ax] (0,0)--(6.45,0) node[below]{$j$};
\draw[ax] (0,0)--(0,2.95) node[above]{$\log s_j$};
\draw[softteal,thick,dashed] (0,2.38)--(6.2,2.38) node[right]{$\log\epsilon$};
\draw[inkblue,thick,dotted] (0,1.55)--(6.2,1.55) node[right]{$\log t$};
\foreach \j/\h in {1/.27,2/.65,3/1.03,4/1.31,5/1.84,6/2.11,7/2.6,8/2.8}{
 \pgfmathsetmacro{\u}{.72*\j}
 \ifnum\j<4
  \fill[softteal!18] (\u-.2,\h) rectangle (\u+.2,1.55);
  \draw[->,very thick,softteal] (\u,\h)--(\u,1.55);
  \draw[treered,ultra thick] (\u,1.6)--(\u,2.35);
 \else\ifnum\j<7
  \draw[treered,ultra thick] (\u,\h)--(\u,2.35);
 \fi\fi
 \fill[navy] (\u,\h)circle(1.85pt);
 \node[below,navy] at(\u,0){\j};
}
\draw[navy,dashed] (2.53,-.3)--(2.53,2.87);
\node[anchor=west]at (8.05,2.56){\textbf{Three directions available}};
\node[anchor=west,sea]at (8.05,1.83){Lift to $\log t$ on the left.};
\node[anchor=west,rust]at (8.05,1.14){Norm cost at $j\le 3$.};
\node[anchor=west,rust]at (8.05,.49){Rank cost at $j>3$.};
\end{scope}
\end{tikzpicture}
\caption{The test at one point $z$. Dots give ordered log singular values on a translated vertical scale. The arrows show the gain from replacing $s_j$ by $\max(s_j,t)$ for $j\le3$. The dark segments up to $\log\epsilon$ are the two costs in \eqref{II:debt}. The true optimum in \eqref{II:roof} differs from this floor by at most $3\log(2)/n$.}\label{II:fig:two}
\end{figure}

\begin{table}[H]\small\centering
\pdfbookmark[1]{Table of results}{front-resultsII}
\caption{Table of results. The last column links to the proofs.}
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}Xr@{}}
\toprule
Hypotheses & Conclusion & Proof\\\midrule
Bounded $*$-moment limit & Vanishing rank fraction and norm suffice. Prescribed budgets have a two-part test. & \pfat{budget}, \pfat{exist}\\
Any complex matrix & One pair of random frames attains the pointwise optimum in integrated log determinant up to a uniform error. & \pfat{haar}\\
Law chosen in advance & Independent Haar frames are minimax. The leading worst loss is $(k/n)\log(n/k)$ when $k/n\to0$. & \pfat{minimax}\\
Block shifts & Equal blocks have sharp thresholds for both bounds. No universal rates suffice. & \pfat{blocks}, \pfat{balance}\\
\bottomrule
\end{tabularx}
\end{table}

Write $U,V$ for independent Haar $n$ by $k$ complex frames, that is, the first $k$ columns of independent Haar unitary matrices. All logarithms are natural.

\begin{maintheorem}\label{II:haar}
For almost every $z$, $\Ord_{k,t}(z)$ is the maximum of $\U_{A+E}(z)$ over $\rank E\le k$ and $\nrm E\le t$, where the norm is the operator norm. Moreover,
\begin{equation}\label{II:error}
 0\le \Ord_{k,t}(z)-\E\U_{A+tUV^*}(z)
 \le c_{n,k}:=\frac{k}{n}\big(1+\log(2n/k)\big)
\end{equation}
with $c_{n,0}=0$. On every bounded measurable $D$,
\[
 \E\|\Ord_{k,t}-\U_{A+tUV^*}\|_{L^1(D)}\le |D|c_{n,k}.
\]
\end{maintheorem}

The optimizing directions can rotate arbitrarily with $z$. The random perturbation in the integral stays fixed. For $f\in C_c^2(\C)$, integrate the difference against $\Delta f/(2\pi)$. The average of $f$ over the perturbed eigenvalues then differs from $\int \Ord_{k,t}\Delta f\,d^2z/(2\pi)$ by at most $c_{n,k}\|\Delta f\|_1/(2\pi)$ in expected absolute value.

Let $A_n$ be uniformly bounded and converge in normalized $*$-moments to a bounded element $a$ of a finite von Neumann algebra with tracial state $\tau$. Thus every word in $A_n,A_n^*$ converges in normalized trace to the corresponding trace of $a,a^*$. Let $\mu_a$ be the Brown measure, with logarithmic potential $u(z)=\tau\log|a-z|$ and $\Delta u=2\pi\mu_a$ \cite{brown}. Write $\mu_B$ for the normalized eigenvalue counting measure of a matrix $B$, including algebraic multiplicities.

\begin{maintheorem}\label{II:budget}
Let $k_n/n\to0$ and $0<t_n\to0$. The following conditions are equivalent.
\begin{enumerate}
\item There exist deterministic $E_n$ with $\rank E_n\le k_n$, $\|E_n\|\le t_n$ and $\mu_{A_n+E_n}\Rightarrow\mu_a$.
\item $\mu_{A_n+t_nU_n V_n^*}\Rightarrow\mu_a$ in probability.
\item $\Ord_{k_n,t_n}\to u$ in $L^1_{\rm loc}(\C)$.
\item For each disk $D$ centred at zero one has
\begin{equation}\label{II:debt}
 \lim_{\epsilon\downarrow0}\limsup_{n\to\infty}
 \frac1n\int_D\left[
 \sum_{j> k_n}\log^+\frac{\epsilon}{s_j(z)}
 +\sum_{j\le k_n}\log^+\frac{\epsilon}{\max(s_j(z),t_n)}
 \right]d^2z=0 .
\end{equation}
\end{enumerate}
Here $\log^+x=\max(0,\log x)$ and the singular values refer to $A_n-zI$.
\end{maintheorem}

\begin{corollary}\label{II:exist}
Some $k_n=o(n)$ and $t_n=o(1)$ always suffice. For countably many such matrix sequences of the same sizes one can choose the same budgets and the same deterministic perturbations for all of them.
\end{corollary}

For a contraction the criterion in \eqref{II:debt} also decides whether one can preserve every singular value. Indeed the first assertion of Theorem~\ref{II:budget} is the feasibility condition in Part~I. No change in either budget is necessary.

\section{Extracting a minor by averaging phases}
\begin{proof}[Proof of Theorem~\ref{II:haar}]\proofmark{haar}
Fix $z$ off the spectrum and write $B=A-zI$. For $T=B^{-1}E$,
\[
 |\det(I+T)|\le\sum_{j=0}^n\|\textstyle\bigwedge^j T\|_1
   =\prod_{j=1}^n(1+\sigma_j(T))\le\prod_{j\le k}(1+t/s_j).
\]
Here $\sigma_j$ are decreasing singular values and $\|\cdot\|_1$ the trace norm. Expand the determinant in traces of exterior powers and use $\sigma_j(T)\le t/s_j$ and the rank bound. Equality is attained by adding $t$ along the first $k$ pairs of left and right singular vectors of $B$.

By unitary invariance take $B=\diag(s_1,\ldots,s_n)$. Put $m=\#\{j\le k:s_j<t\}$. Replacing each $s_j+t$ in the optimum by $\max(s_j,t)$ loses at most $k\log2$ before division by $n$. We show that a single minor pays for what is left.

Multiply the rows of $U$ and its columns by independent uniform phases $x_i$ and $y_j$. The determinant
\[
 P(x,y)=\det(B+t\,\diag(x)U\diag(y)V^*)
\]
is affine in each phase separately. Indeed its expansion by the perturbed principal minors, followed by Cauchy--Binet, has terms indexed by row and column sets $I,J$ with $|I|=|J|$. The coefficient of $x_Iy_J=\prod_{i\in I}x_i\prod_{j\in J}y_j$ is
\[
 t^{|I|}\left(\prod_{i\notin I}s_i\right)
          \det U_{I,J}\,\overline{\det V_{I,J}} .
\]
The circle mean of $\log|a+be^{i\theta}|$ equals $\log\max(|a|,|b|)$. Integrating one variable at a time therefore bounds the mean log modulus below by the log modulus of any selected coefficient. This iteration is valid also with zeros, by applying Tonelli to a constant upper bound minus the logarithm. Select $I=J=\{1,\ldots,m\}$, with empty determinant one. The phase multiplications preserve the frame law.

For either frame $U$, the leading square minor of order $m$ satisfies
\begin{equation}\label{II:corner}
 -2\E\log|\det U_{I,J}|=\sum_{j=1}^{m}(H_{n-j}-H_{m-j})\le m(1+\log(n/m)),
\end{equation}
where $H_d=\sum_{i=1}^d i^{-1}$ and the right side is zero for $m=0$. In fact, orthogonalize $m$ independent standard complex Gaussian columns in dimension $n$. The squared minor is the ratio of the Gram determinant of the first $m$ rows to that of all rows. Successive squared distances have gamma laws with shapes $d-j+1$ in dimension $d$, by rotational invariance. The difference of their expected logarithms is the harmonic sum in \eqref{II:corner}, by the gamma recurrence. Summing first in the dimension gives $\sum_{d=m}^{n-1}(H_d-H_{d-m})$, or equivalently $nH_n-(n-m)H_{n-m}-mH_m$. Bound $H_n-H_m$ by $\log(n/m)$ and $(n-m)(H_n-H_{n-m})$ by $m$. Monotonicity of $v(1+\log(n/v))$ completes the pointwise bound. Integration of the nonnegative difference proves the last assertion.
\end{proof}

\subsection{The best law chosen before seeing the matrix}

Suppose the perturbation law must be fixed before a matrix $B$ is given. Let $L(B,E)$ be the logarithm of the largest attainable absolute determinant under the two bounds minus $\log|\det(B+E)|$, all divided by $n$. Take only $B$ with nullity at most $k$, so the optimum is positive. Formula \eqref{II:roof} at zero extends to these $B$ by continuity of the maximum on the compact perturbation set. The selected minor in the phase proof is still nonzero almost surely, so \eqref{II:error} holds at these points too.

\begin{maintheorem}\label{II:minimax}
For $1\le k\le n$, independent Haar frames minimize the worst expected loss among all laws of matrices $E$ of rank at most $k$ and norm at most $t$. More precisely,
\[
 \frac1n\log\binom nk\ \le\ \inf_{\mathcal L(E)}\sup_B\E L(B,E)
 = \sup_B\E L(B,tUV^*)\ \le\ c_{n,k}.
\]
For $k/n\to0$ the minimax loss is asymptotic to $(k/n)\log(n/k)$, uniformly in $t>0$.
\end{maintheorem}

\begin{proof}\proofmark{minimax}
Multiply $E$ on the left and right by independent Haar unitaries. The expected loss for each $B$ is then an average of the previous losses over its unitary orbit, hence bounded by the previous supremum. Conditional on the singular values the new matrix has the form $U\diag(a_1,\ldots,a_k)V^*$ with $0\le a_i\le t$. Rotating column $i$ of $U$ by a uniform phase preserves the law. The determinant is affine in $a_i$ times that phase, since the corresponding term has rank one. The circle formula in the proof of Theorem~\ref{II:haar} makes the averaged log modulus nondecreasing in each $a_i$. Thus taking all of them equal to $t$ decreases the loss for every $B$ after symmetrization. The argument is valid for infinite loss by the same nonnegative integral convention.

Now take $B=\diag(0_k,I_{n-k})$. In the expansion by perturbed principal minors, all $k$ zero positions must be selected and no larger minor survives. The optimum is $t^k$ while the Haar determinant in modulus is $t^k|\det U_{I,I}\det V_{I,I}|$, with $I=\{1,\ldots,k\}$. Formula \eqref{II:corner} gives expected loss
\[
 \frac1n\sum_{j=1}^k(H_{n-j}-H_{k-j})
 \ge \frac1n\sum_{j=1}^k\log\frac{n-j+1}{k-j+1}
 =\frac1n\log\binom nk .
\]
Each ratio is at least $n/k$. Together with \eqref{II:error} this proves the asymptotic.
\end{proof}

\begin{research}\label{question-3}
For $k/n\to\rho\in(0,1)$, what is the limit of the minimax loss in Theorem~\ref{II:minimax}? Are matrices with exactly two singular values asymptotically extremal at every $\rho$?
\end{research}

\section{The two costs of a prescribed perturbation}
\begin{proof}[Proof of Theorem~\ref{II:budget}]\proofmark{budget}
All spectra are in one fixed disk. On probability measures supported there, weak convergence is equivalent to local $L^1$ convergence of the logarithmic potentials to the potential of the given limit. In one direction truncate the logarithm from below at $\log\epsilon$. The omitted $L^1$ norm on any disk is at most
$\int_{|v|\le\epsilon}\log(\epsilon/|v|)\,d^2v=\pi\epsilon^2/2$
by Fubini, and the truncated kernels are continuous. In the other direction apply the distributional Laplacian and use compact support.

Define
\[
 \cut_{n,\epsilon}(z)=\frac1n\sum_j\log\max(\epsilon,s_j(z)),
 \qquad u_\epsilon(z)=\tau\log\max(\epsilon,|a-z|).
\]
For fixed $\epsilon>0$ the first converges to the second in $L^1(D)$ by polynomial approximation in the squared singular value, moment convergence and bounded convergence. As $\epsilon\downarrow0$, $u_\epsilon\downarrow u$ in $L^1(D)$ by local integrability of the Brown potential.

Replace $s_j+t_n$ for $j\le k_n$ in \eqref{II:roof} by $\max(s_j,t_n)$, obtaining $W_n$. Then
\[
 0\le\Ord_{k_n,t_n}-W_n\le(k_n/n)\log 2,\qquad
 W_n\le\cut_{n,\epsilon}\quad(t_n\le\epsilon).
\]
Thus $\|(\Ord_{k_n,t_n}-u)_+\|_{L^1(D)}\to0$. If the first condition holds, the potential of its perturbation bounds the optimum from below and tends to $u$ in local $L^1$. This proves the third condition. Conversely the third gives the second by Theorem~\ref{II:haar} and Markov's inequality. Convergence in probability in a metric for weak convergence permits choosing deterministic realizations with distance tending to zero.

Finally the integral in \eqref{II:debt}, with its normalization, equals $\|\cut_{n,\epsilon}-W_n\|_{L^1(D)}$ once $t_n\le\epsilon$. Its difference from $\|u-W_n\|_{L^1(D)}$ is bounded by $\|\cut_{n,\epsilon}-u\|_{L^1(D)}$. The iterated limit gives the equivalence of the last two conditions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{II:exist}]\proofmark{exist}
We can choose a common $t_n\downarrow0$ so slowly that $\cut_{n,t_n}\to u$ locally in $L^1$ for each sequence. Use successive fixed cutoffs $1/j$, retaining the $j$th cutoff until all larger sizes satisfy the convergence bound $1/j$ to $u_{1/j}$ for the first $j$ sequences on the first $j$ disks of integer radii. We take $t_n<1$ by starting at $j=2$.

Set $k_n=\lceil n/\sqrt{\log(1/t_n)}\rceil\wedge n$. On a fixed disk choose $C>1$ larger than every $\|A_n\|+|z|$ for the sequence considered. If more than $k_n$ singular values are below $t_n$, then
\[
  \log C-\U_{A_n}(z)\ge(k_n/n)\log(1/t_n).
\]
The left side has bounded $L^2(D)$ norm uniformly in $n$. It is the average of translates of $\log(C/|z|)$ by the eigenvalues, and the logarithm is locally square integrable. Consequently
\[
 0\le\int_D(\cut_{n,t_n}-W_n)\,d^2z
 \le\frac{\|\log C-\U_{A_n}\|_{L^2(D)}^2}{(k_n/n)\log(1/t_n)}
 \longrightarrow0.
\]
This proves the third condition. The same random frames now work in probability for every sequence. Take a bounded metric for weak convergence and sum the distances with weights $2^{-j}$. Their expectation tends to zero by dominated convergence. Choose realizations with sum at most twice this expectation.
\end{proof}

\section{How many directions are necessary?}
\begin{proposition}\label{II:blocks}
For every prescribed $k_n=o(n)$ there are contractions $A_n$ converging in $*$-moments to a Haar unitary for which no perturbations of rank at most $k_n$ and norm at most one give the uniform law on the unit circle in the limit.
\end{proposition}
\begin{proof}\proofmark{blocks}
Let $l_n=\lfloor\sqrt{n/(k_n+1)}\rfloor$ for all sufficiently large $n$. Take nilpotent shifts of length $l_n$ and one shorter block for the remainder if needed. Closing each shift into a cycle changes a fraction $o(1)$ of the rank, hence changes each fixed word's normalized trace by $o(1)$ by telescoping. The cycles have the claimed limit. For any allowed $E$, the image of $(A_n+E)^{l_n}$ lies in $\sum_{j<l_n} A_n^j\operatorname{im} E$ by expanding at the first occurrence of $E$ from the left. Its dimension is at most $k_n l_n=o(n)$. The generalized eigenspaces for all nonzero eigenvalues lie in this image. Thus the perturbed eigenvalue law tends to the point mass at zero.
\end{proof}

\begin{proposition}\label{II:balance}
Let $A$ consist of $m$ nilpotent shifts of length $\ell$, with $n=m\ell$, $\ell\to\infty$ and $t\to0$ through positive values. There exist perturbations of rank at most $k$ and norm at most $t$ giving the uniform law on the unit circle in the limit if and only if
\[
                  (m-k)_+=o(m),\qquad \log(1/t)=o(\ell).
\]

\end{proposition}
\begin{proof}\proofmark{balance}
The image argument above forces an atom of mass at least $(1-k/m)_+$ at zero in each finite eigenvalue measure. Along any subsequence with a fixed positive lower bound on that mass, weak convergence to the circle is impossible. Also
\[
 \|(A+E)^\ell\|=\|(A+E)^\ell-A^\ell\|\le \ell t(1+t)^{\ell-1}
\]
by telescoping. If $\log(1/t)\ge c\ell$ along a subsequence for some $c>0$, the limsup of the spectral radii there is at most $e^{-c}$. Conversely, close $\min(k,m)$ blocks by a corner entry $t$ in each. Their eigenvalues are the $\ell$th roots of $t$, with radii tending to one. The unclosed fraction tends to zero.
\end{proof}

Thus even without a rank restriction no prescribed rate $t_n\downarrow0$ suffices for every sequence. Take equal blocks of length $\ell_n=\min(\lfloor\sqrt n\rfloor,\lfloor\sqrt{\log(1/t_n)}\rfloor)$ for large $n$ and a shorter remainder. The same power bound sends the spectral radius to zero.

\begin{research}\label{question-4}
Given a bounded sequence converging in $*$-moments, which probability measures occur as limits under perturbations of vanishing norm and rank $o(n)$? The pointwise upper bound forces their logarithmic potentials to lie below the Brown potential almost everywhere. Attaining a specified smaller potential requires simultaneous control of the losses across the plane.
\end{research}
\par\endgroup

\par\Needspace{7\baselineskip}

\end{document}